\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\ceil}[1]{\lceil #1\rceil}
\newcommand{\PP}{\mathsf{P}}
\newcommand{\RR}{\mathsf{R}}

\title{Header Size for Local Failover Routing\\ Around Two Link Failures in Directed Networks}
\hypersetup{pdftitle={Header Size for Local Failover Routing Around Two Link Failures in Directed Networks},pdfauthor={Sebastian Senge}}
\author{Sebastian Senge\\ Independent Researcher}
\date{}

\begin{document}
\maketitle

\begin{abstract}
In local failover routing, every node of a network forwards packets by a rule that is fixed in advance. The rule sees the failed outgoing links of its own node and a small rewritable header carried by the packet, and nothing else about the failures. We study directed networks with $n$ nodes and at most two link failures. A packet must arrive whenever the failures leave a route to the destination from every node that the source can still reach. We ask how many different header values are needed. The previous best bounds are $\floor{n/3}$ values from below and $1+2\floor{2(n-1)/3}$ values from above. We show that at least $\floor{(n+5)/3}$ values are needed for some network on $n$ nodes, for every $n\ge7$, and that $n+4$ values always suffice, which is fewer than before for $n=16$ and for all $n\ge18$. In bits, the lower and the upper bound now differ by at most $2$ instead of at most $3$. For the lower bound, every set of failures in a chain of small gadgets leaves its own set of routes, and a packet on such a route never meets a failed link, so that only the header can tell it which route to take. For the upper bound, the network is cut into regions at nodes that all routes must pass, the same header values are used again in every region, and a few extra values, chosen by a binary covering array, handle failures in two different regions. For the networks of the lower bound and their source and destination we determine the number of header values exactly.
\end{abstract}

\section{Introduction}

Networks react to link failures faster than routing tables can be recomputed by using rules that are installed in advance. In \emph{local failover routing}, a node that receives a packet looks at the link on which the packet came in, at its own outgoing links that have failed, at the source and destination of the packet, and at a few rewritable bits in the packet header. From this it determines the outgoing link and the new content of the header. The node is not told about failures elsewhere. The cost of a scheme is the size of the rewritable header.

We consider directed networks and at most two failures. This case was studied in~\cite{src}, where the header size was determined up to an additive constant. In terms of the number of different header values, the bounds of~\cite{src} are
\begin{equation}\label{eq:known}
\Big\lfloor\frac n3\Big\rfloor\ \le\ N(n)\ \le\ U(n):=1+2\Big\lfloor\frac{2(n-1)}3\Big\rfloor ,
\end{equation}
where $N(n)$ is the smallest number of header values that is sufficient for all simple directed networks with $n$ nodes; the precise definition is in Section~\ref{sec:model}. The theorem behind the lower bound is stated for $n\ge9$. In bits, these are $\ceil{\log_2\floor{n/3}}$ and $\ceil{\log_2U(n)}$, which differ by at most $3$~\cite{src}. Earlier lower bounds for two failures were doubly logarithmic in $n$~\cite{cover}, and bounds for more failures are in~\cite{multi,src}. The exact header size for two failures is stated as an open question in~\cite{src}.

\paragraph{Results.}
We improve both sides of~\eqref{eq:known}.

\begin{theorem}\label{thm:lower}
For every $n\ge7$, $N(n)\ge\floor{(n+5)/3}$.
\end{theorem}

\begin{theorem}\label{thm:upper}
For every $n\ge2$, $N(n)\le n+4$.
\end{theorem}

Together with~\eqref{eq:known}, $\floor{(n+5)/3}\le N(n)\le\min\{n+4,U(n)\}$ for $n\ge7$. Corollary~\ref{cor:bits} says what this means for the header size in bits.

\begin{corollary}\label{cor:bits}
Let $n\ge7$, $L(n)=\floor{(n+5)/3}$ and $U'(n)=\min\{n+4,U(n)\}$.
\begin{enumerate}
\item[(a)] $\ceil{\log_2U(n)}-\ceil{\log_2L(n)}\le2$ and $\ceil{\log_2(n+4)}-\ceil{\log_2L(n)}\le2$.
\item[(b)] For $n\ge9$, $\ceil{\log_2L(n)}$ equals $\ceil{\log_2\floor{n/3}}+1$ if $3\cdot2^k-2\le n\le3\cdot2^k+2$ for some integer $k\ge2$, and it equals $\ceil{\log_2\floor{n/3}}$ otherwise.
\item[(c)] $n+4<U(n)$ holds exactly for $n=16$ and $n\ge18$. The number $\ceil{\log_2U'(n)}$ equals $\ceil{\log_2U(n)}-1$ if $3\cdot2^{k-2}+1\le n\le2^k-4$ for some integer $k\ge5$, and it equals $\ceil{\log_2U(n)}$ otherwise.
\end{enumerate}
\end{corollary}

So the lower bound in bits increases by one for $n=10,\dots,14$, $22,\dots,26$, $46,\dots,50$ and so on, and the upper bound in bits decreases by one for $n=25,\dots,28$, $49,\dots,60$, $97,\dots,124$ and so on. For other $n$ the gain is in the number of values only. Table~\ref{tab:bounds} lists examples.

\begin{table}[ht]
\centering
\begin{tabular}{rcccccccc}
\toprule
 & \multicolumn{4}{c}{header values} & \multicolumn{4}{c}{header bits}\\
\cmidrule(lr){2-5}\cmidrule(lr){6-9}
 & \multicolumn{2}{c}{lower bound} & \multicolumn{2}{c}{upper bound} & \multicolumn{2}{c}{lower bound} & \multicolumn{2}{c}{upper bound}\\
$n$ & previous & new & previous & new & previous & new & previous & new\\
\midrule
9 & 3 & 4 & 11 & 11 & 2 & 2 & 4 & 4\\
10 & 3 & 5 & 13 & 13 & 2 & 3 & 4 & 4\\
13 & 4 & 6 & 17 & 17 & 2 & 3 & 5 & 5\\
16 & 5 & 7 & 21 & 20 & 3 & 3 & 5 & 5\\
18 & 6 & 7 & 23 & 22 & 3 & 3 & 5 & 5\\
25 & 8 & 10 & 33 & 29 & 3 & 4 & 6 & 5\\
50 & 16 & 18 & 65 & 54 & 4 & 5 & 7 & 6\\
100 & 33 & 35 & 133 & 104 & 6 & 6 & 8 & 7\\
200 & 66 & 68 & 265 & 204 & 7 & 7 & 9 & 8\\
\bottomrule
\end{tabular}
\caption{Bounds on the header size for two failures. ``Previous'' is the previous best bound~\cite{src}; the new upper bound is $\min\{n+4,U(n)\}$.}
\label{tab:bounds}
\end{table}

For the networks that we use in the proof of Theorem~\ref{thm:lower}, the lower bound is exact.

\begin{proposition}\label{prop:exact}
For every $l\ge2$, the network $G_l$ of Section~\ref{sec:lower}, which has $3l+1$ nodes, needs exactly $l+2$ header values for its source $s$ and its destination $t$.
\end{proposition}

To our knowledge the bounds of Theorems~\ref{thm:lower} and~\ref{thm:upper} are new.

\paragraph{Ideas.}
In the lower bound of~\cite{src}, a path of length about $2n/3$ is connected to a second path by $\floor{n/3}$ arcs, and two failures can force the packet to cross by any prescribed one of them. The failures lie one step beside the surviving route, so the packet does not notice them. We keep this principle and state it as a lemma (Lemma~\ref{lem:hidden}) that counts failure sets with pairwise disjoint sets of surviving routes. We then double the entrance of the chain. This gives one additional failure set at each end of the chain, at the cost of a single additional node in total.

For the upper bound, the scheme of~\cite{src} follows a path $P$ from $s$ to $t$, and when an arc of $P$ fails, the header stores the number of this arc and one more bit. This takes two values for every arc of $P$ that can fail. There can be more than $n/2$ such arcs only if some nodes of the network separate $s$ from $t$. We cut the network at these nodes and number the arcs of $P$ separately in each region, so that values are used more than once. A node knows its own region, but in other regions the stored number is ambiguous. This matters only if the two failures are in different regions, and for this case a small number of additional values is enough.

\paragraph{Scope and limits.}
All networks are simple directed graphs: there are no parallel arcs, while a pair of opposite arcs is allowed. Theorem~\ref{thm:upper} uses this. Rules are deterministic and may be computed from the whole network, and they may depend on source and destination, as in~\cite{src}. Header sizes are measured for headers of a fixed length, so that $B$ bits give $2^B$ values. We make no statement about the length of the routes or the size of the tables.

\section{Model}\label{sec:model}

Let $G=(V,E)$ be a simple directed graph with $n\ge 2$ nodes. For a set $F\subseteq E$ of failed arcs, $G-F$ is the graph $(V,E\setminus F)$. For a node $v$, let $F_v$ be the set of arcs of $F$ with tail $v$.

Let $B$ be a finite set of \emph{header values}. A \emph{rule} at $v$ maps a tuple $(\mathrm{in},F_v,s,t,b)$ to a pair $(\mathrm{out},b')$. Here $\mathrm{in}$ is the arc on which the packet arrived, or a special symbol if the packet starts at $v$; $s$ and $t\ne s$ are the source and the destination of the packet; $b\in B$ is the current header value; $\mathrm{out}$ is an arc with tail $v$ that is not in $F_v$; and $b'\in B$ is the new header value. If all arcs with tail $v$ have failed, the packet is stuck. A packet starts at $s$ with a fixed value of $B$, and it is delivered when it reaches $t$ for the first time. The source $s$ may thus act differently on a packet that starts there and on a packet that returns.

\begin{definition}
A set $F\subseteq E$ with $|F|\le2$ is \emph{valid} for $(s,t)$ if every node that is reachable from $s$ in $G-F$ reaches $t$ in $G-F$. A \emph{scheme} for $(G,s,t)$ is a set $B$ with a rule for every node such that the packet from $s$ to $t$ is delivered under every valid $F$. Let $N(G,s,t)$ be the least $|B|$ of a scheme, $N(G)=\max_{s\ne t}N(G,s,t)$, and let $N(n)$ be the maximum of $N(G)$ over all simple directed graphs $G$ with $n$ nodes.
\end{definition}

Since rules see $s$ and $t$, schemes for different pairs can use the same values, and $N(G)$ is the number of values that is needed to serve all pairs of $G$.

\begin{remark}[Relation to the model of~\cite{src}]\label{rem:model}
The network class, the arguments of a rule and the condition on $F$ are those of~\cite{src}. There are two differences in presentation. First, in~\cite{src} a node finds a failed outgoing arc when it tries to use it; the arc is then added to the set $F_v$ that the rule sees, and the rule is applied again. Our results hold for both readings. In the lower bound, the packet is observed only at nodes without failed outgoing arcs, where $F_v=\emptyset$ in both readings. In the upper bound, the rule goes through a fixed order of arcs and takes the first one that has not failed, which can be done by trying. Secondly, the header in~\cite{src} is a bit string and its size is the largest number of bits. As in the proofs there, we count $2^B$ values for $B$ bits, that is, the length of the header carries no information.
\end{remark}

\begin{remark}\label{rem:values}
The lower bound in~\cite{src} is stated in bits. Its proof constructs, for $\ell=\floor{n/3}$, a network with $\ell$ failure sets, each of which leaves a single route, and the argument there is that fewer than $\ell$ values allow fewer than $\ell$ routes. This is the bound $\floor{n/3}\le N(n)$ in~\eqref{eq:known}; it also follows from Lemma~\ref{lem:hidden} below, since the surviving route avoids the tails of the failed arcs.
\end{remark}

\section{The lower bound}\label{sec:lower}

\begin{lemma}\label{lem:hidden}
Let $G$ be a directed graph in which $(s,u)$ is the only arc with tail $s$, where $u\neq t$, and let $H=G-s$ be the graph without the node $s$. Let $\mathcal F$ be a family of valid failure sets that do not contain $(s,u)$. For $F\in\mathcal F$ let $W(F)$ be the set of all walks from $u$ to $t$ in $H-F$ that visit $t$ only at their end. Assume that
\begin{enumerate}
\item[(a)] for every $F\in\mathcal F$, no walk in $W(F)$ visits the tail of an arc of $F$;
\item[(b)] $W(F)\cap W(F')=\emptyset$ for any two different $F,F'\in\mathcal F$.
\end{enumerate}
Then $N(G,s,t)\ge|\mathcal F|$.
\end{lemma}

\begin{proof}
Fix a scheme and let $F\in\mathcal F$. Under $F$ the packet is delivered after finitely many steps. It starts at $s$ and can leave $s$ only on $(s,u)$, so there is a last time at which it crosses $(s,u)$. Let $b(F)$ be the header value that it carries then. Afterwards it does not visit $s$ again, because it would have to leave $s$ on $(s,u)$ once more. So the rest of its way is a walk $w(F)\in W(F)$.

By (a), no node of $w(F)$ has a failed outgoing arc. So at every node of $w(F)$ the rule is applied with an empty set of failed arcs. The first step is made at $u$ with incoming arc $(s,u)$ and header value $b(F)$, and every later step is determined by the arc and the value that the previous step produced. Hence $w(F)$ is determined by $b(F)$ alone: it is the walk obtained from the rules with incoming arc $(s,u)$, value $b(F)$ and no failures. If $b(F)=b(F')$ for two different $F,F'\in\mathcal F$, then $w(F)=w(F')$, which contradicts (b). So $F\mapsto b(F)$ is injective, and there are at least $|\mathcal F|$ header values.
\end{proof}

The values counted in this proof are carried on the arc $(s,u)$. So it does not matter how the packet is treated at $s$, including at its start.

\paragraph{The network $G_l$.}
Let $l\ge2$. The nodes of $G_l$ are
\[
s,\ u,\ p,\ q,\ b_1,\ v_1,\qquad a_j,\ b_j,\ v_j\ \ (2\le j\le l-1),\qquad t=v_l .
\]
These are $6+3(l-2)+1=3l+1$ nodes. Put $a_l:=t$, so that $t$ has the three names $t,v_l,a_l$. The arcs are
\begin{itemize}
\item $s\to u$, $u\to p$, $u\to q$, and $x\to v_1$, $x\to b_1$ for $x\in\{p,q\}$;
\item $b_j\to a_{j+1}$ and $v_j\to v_{j+1}$ for $1\le j\le l-1$;
\item $a_j\to b_j$ and $a_j\to v_j$ for $2\le j\le l-1$;
\item $x\to s$ for every node $x\notin\{s,t\}$.
\end{itemize}
There are no parallel arcs. The graph $H=G_l-s$ has no directed cycle. In it there are two chains: the \emph{upper chain} $v_1,v_2,\dots,v_l=t$ and the \emph{lower chain} $b_1,a_2,b_2,\dots,a_{l-1},b_{l-1},a_l=t$. It is possible to change from the lower to the upper chain at $a_j$, but not back.

A walk from $u$ to $t$ in $H$ goes to some $x\in\{p,q\}$. Then it either enters the upper chain at $v_1$, or it enters the lower chain at $b_1$ and leaves it on $a_i\to v_i$ for some $2\le i\le l-1$, or it stays on the lower chain until $b_{l-1}\to t$. We denote these walks by $(x,1)$, $(x,i)$ and $(x,l)$. So there are exactly $2l$ walks $(x,i)$ with $x\in\{p,q\}$ and $1\le i\le l$:
\begin{align*}
(x,1)&:\ u,x,v_1,v_2,\dots,v_l;\\
(x,i)&:\ u,x,b_1,a_2,b_2,\dots,b_{i-1},a_i,v_i,v_{i+1},\dots,v_l\qquad(2\le i\le l-1);\\
(x,l)&:\ u,x,b_1,a_2,b_2,\dots,a_{l-1},b_{l-1},t .
\end{align*}

\paragraph{Example: $l=3$, $n=10$.}
The nodes are $s,u,p,q,b_1,v_1,a_2,b_2,v_2,t$. Apart from the arcs to and from $s$, the arcs are $u\to p$, $u\to q$, $p\to v_1$, $p\to b_1$, $q\to v_1$, $q\to b_1$, $b_1\to a_2$, $a_2\to b_2$, $a_2\to v_2$, $b_2\to t$, $v_1\to v_2$, $v_2\to t$. The five failure sets in Table~\ref{tab:example} leave five disjoint sets of routes.

\begin{table}[ht]
\centering
\begin{tabular}{lll}
\toprule
failed arcs & surviving routes from $u$ to $t$ & names\\
\midrule
$q\to v_1$, $b_1\to a_2$ & $u,p,v_1,v_2,t$ & $(p,1)$\\
$p\to v_1$, $b_1\to a_2$ & $u,q,v_1,v_2,t$ & $(q,1)$\\
$q\to b_1$, $v_2\to t$ & $u,p,b_1,a_2,b_2,t$ & $(p,3)$\\
$p\to b_1$, $v_2\to t$ & $u,q,b_1,a_2,b_2,t$ & $(q,3)$\\
$v_1\to v_2$, $b_2\to t$ & $u,p,b_1,a_2,v_2,t$ and $u,q,b_1,a_2,v_2,t$ & $(p,2)$, $(q,2)$\\
\bottomrule
\end{tabular}
\caption{The failure sets for $n=10$. No surviving route visits the tail of a failed arc.}
\label{tab:example}
\end{table}

Consider the first line. A packet that goes to $q$ finds that $q\to v_1$ has failed, and one that goes to $b_1$ finds that $b_1\to a_2$ has failed. In both cases it can return to $s$ and try again. But in the end it has to take the route $u,p,v_1,v_2,t$, and on this route every node sees only working arcs. At $u$ and at $p$ the situation looks the same as in the other lines of the table, and only the header can tell the packet to go to $p$ and then to $v_1$. So each line needs a header value of its own, and five values are necessary, that is, three bits. The bound $\floor{n/3}$ gives three values and two bits for $n=10$. For $n=7$ ($l=2$) the nodes $a_2,b_2,v_2$ are missing, $b_1$ and $v_1$ have arcs to $t$, the last line of the table disappears, and four values are necessary.

\begin{proof}[Proof of Theorem~\ref{thm:lower}]
First let $n=3l+1$ with $l\ge2$. We apply Lemma~\ref{lem:hidden} to $G_l$ and the following sets.
\begin{enumerate}
\item[(i)] $\{q\to v_1,\ b_1\to a_2\}$. All routes $(x,i)$ with $i\ge2$ use $b_1\to a_2$, and $(q,1)$ uses $q\to v_1$. The route $(p,1)$ uses neither. So exactly $(p,1)$ survives. Its nodes are $u,p,v_1,\dots,v_l$, and it does not visit $q$ or $b_1$.
\item[(i$'$)] $\{p\to v_1,\ b_1\to a_2\}$. By symmetry, exactly $(q,1)$ survives, and it does not visit $p$ or $b_1$.
\item[(ii)] $\{q\to b_1,\ v_{l-1}\to t\}$. All routes $(x,i)$ with $i\le l-1$ use $v_{l-1}\to t$, and $(q,l)$ uses $q\to b_1$. So exactly $(p,l)$ survives. It visits neither $q$ nor any of $v_1,\dots,v_{l-1}$.
\item[(ii$'$)] $\{p\to b_1,\ v_{l-1}\to t\}$. By symmetry, exactly $(q,l)$ survives, and it visits neither $p$ nor $v_{l-1}$.
\item[(iii)] $\{v_{j-1}\to v_j,\ b_j\to a_{j+1}\}$ for each $j$ with $2\le j\le l-1$. The routes $(x,i)$ with $i<j$ use the first arc, and those with $i>j$ use the second. The routes $(p,j)$ and $(q,j)$ use neither, since they leave the lower chain at $a_j$ and enter the upper chain at $v_j$. So exactly these two survive, and they visit neither $v_{j-1}$ nor $b_j$.
\end{enumerate}
These are $4+(l-2)=l+2$ sets. Their sets of surviving routes are pairwise disjoint and nonempty, so the sets are different, and (b) holds. We have also seen that (a) holds. It remains to check that the sets are valid. None of them contains $s\to u$ or an arc with head $s$. So in $G_l-F$ every node other than $t$ has an arc to $s$ or is $s$, and from $s$ one can go to $u$ and along a surviving route to $t$. Hence every node reaches $t$. Lemma~\ref{lem:hidden} gives $N(3l+1)\ge l+2=(n+5)/3$.

Now let $n=3l+1+r$ with $l\ge2$ and $r\in\{1,2\}$. Add $r$ new nodes to $G_l$, each with a single arc, which goes to $s$. The new nodes are not reachable from $s$. They lie on no walk from $u$ to $t$, and they reach $t$ through $s$. So the same sets are valid and the lemma applies as before. This gives $N(n)\ge l+2$, and $\floor{(n+5)/3}=\floor{(3l+6+r)/3}=l+2$.
\end{proof}

\begin{remark}
The sets in this proof remain admissible if a scheme is required to deliver the packet whenever $s$ still reaches $t$, since this is a weaker condition on $F$. So the lower bound holds for that stronger requirement as well. It also holds if parallel arcs are allowed, since this only enlarges the class of networks.
\end{remark}

\section{The upper bound}

In this section we prove Theorem~\ref{thm:upper}. Fix $G$ and a pair $s\ne t$.

\subsection{Reduction and failable arcs}

If $t$ is not reachable from $s$ in $G$, no $F$ is valid and there is nothing to show. Otherwise let $G_1$ be obtained from $G$ by deleting all arcs with tail $t$, and let $G'$ be the subgraph of $G_1$ induced by the nodes that are reachable from $s$ in $G_1$ and reach $t$ in $G_1$. Since there is a simple path from $s$ to $t$, which uses no arc with tail $t$, both $s$ and $t$ are in $G'$. If $x$ is a node of $G'$, then all nodes on a simple path from $s$ to $x$ and on a simple path from $x$ to $t$ in $G_1$ are also in $G'$. So in $G'$, too, every node is reachable from $s$ and reaches $t$.

\begin{lemma}\label{lem:reduce}
Let $F$ be valid in $G$. Then $F\cap E(G')$ is valid in $G'$, and a scheme for $(G',s,t)$ gives a scheme for $(G,s,t)$ with the same number of values.
\end{lemma}

\begin{proof}
Let $x$ be a node that is reachable from $s$ in $G'-F$. It is then reachable from $s$ in $G-F$, so there is a simple path $Q$ from $x$ to $t$ in $G-F$. No arc of $Q$ has tail $t$, so $Q$ lies in $G_1$. Every node of $Q$ is reachable from $s$ in $G_1$, through $x$, and reaches $t$ along $Q$. So $Q$ lies in $G'-F$, which shows that $F\cap E(G')$ is valid in $G'$.

For the second statement, let the nodes of $G'$ use the scheme for $G'$ and ignore failed arcs outside $G'$. Since $F\cap E(G')$ is valid in $G'$, the packet is delivered.
\end{proof}

Since $G'$ has at most $n$ nodes, it suffices to prove the theorem for $G'$. We write $G$ for $G'$ and $n$ for its number of nodes from now on. So \emph{every node is reachable from $s$ and reaches $t$, and $t$ has no outgoing arcs}.

An arc $(x,y)$ is called \emph{failable} in a graph $H$ if $x$ reaches $t$ in $H-(x,y)$.

\begin{lemma}\label{lem:failable}
Let $F$ be valid and let $x$ be reachable from $s$ in $G-F$.
\begin{enumerate}
\item[(a)] Every arc of $F$ with tail $x$ is failable in $G$.
\item[(b)] If $F=\{e,f\}$ with $e\neq f$ and $x$ is the tail of $f$, then $f$ is failable in $G-e$.
\end{enumerate}
\end{lemma}

\begin{proof}
Since $F$ is valid, $x$ reaches $t$ in $G-F$. The graph $G-F$ is contained in $G-e'$ for every $e'\in F$, which gives (a), and it equals $(G-e)-f$ in the situation of (b).
\end{proof}

A \emph{spanning in-tree} of $G$ is a set of arcs that contains exactly one arc with tail $v$ for every $v\ne t$, such that following these arcs from any node leads to $t$.

\begin{lemma}\label{lem:trees}
Let $H$ be a simple directed graph in which every node reaches $t$. Then $H$ has two spanning in-trees such that every arc contained in both is not failable in $H$.
\end{lemma}

\begin{proof}
This is the argument used in~\cite{src}. Add a second copy of every arc that is not failable, and call the resulting multigraph $H^+$. Let $S$ be a nonempty set of nodes without $t$. At least one arc of $H$ leaves $S$, since the nodes of $S$ reach $t$. If exactly one arc $(x,y)$ of $H$ leaves $S$, then $x\in S$ does not reach $t$ without it, so $(x,y)$ is not failable and has two copies in $H^+$. So at least two arcs of $H^+$ leave $S$. By the theorem on edge-disjoint branchings~\cite{edmonds}, $H^+$ has two arc-disjoint spanning in-trees to $t$. An arc of $H$ that occurs in both has two copies, hence is not failable.
\end{proof}

\begin{lemma}\label{lem:minus}
If $e=(x,y)$ is failable in $G$, then every node reaches $t$ in $G-e$. So Lemma~\ref{lem:trees} applies to $G-e$.
\end{lemma}

\begin{proof}
Let $v$ be a node and $Q$ a path from $v$ to $t$ in $G$. If $Q$ uses $e$, follow $Q$ until its first visit of $x$ and continue on a path from $x$ to $t$ in $G-e$.
\end{proof}

\subsection{Layers and regions}

For a node $v$ let $d(v)$ be the least number of failable arcs (of $G$) on a path from $v$ to $t$. Let $h=d(s)$, $L_j=\{v:d(v)=j\}$ and $S_j=\{v:d(v)\ge j\}$.

For an arc $(v,w)$ we have $d(v)\le d(w)+1$, and $d(v)\le d(w)$ if the arc is not failable. Therefore
\begin{equation}\label{eq:cut}
\text{every arc that leaves $S_j$, $j\ge1$, is failable and goes from $L_j$ to $L_{j-1}$.}
\end{equation}
Let $P$ be a simple path from $s$ to $t$ with exactly $h$ failable arcs. If $v$ lies on $P$, the part of $P$ from $v$ to $t$ has exactly $d(v)$ failable arcs, since otherwise replacing it by a better path would give a walk from $s$ to $t$ with fewer than $h$ failable arcs. So $d$ does not increase along $P$, it drops by $1$ at every failable arc, and it is constant along the other arcs. Let $e_h,e_{h-1},\dots,e_1$ be the failable arcs of $P$ in this order; $e_j$ goes from $L_j$ to $L_{j-1}$. In particular $L_0,\dots,L_h$ are not empty.

\begin{lemma}\label{lem:three}
For $1\le j\le h$, $|L_j|+|L_{j-1}|\ge3$.
\end{lemma}

\begin{proof}
Otherwise $L_j=\{x\}$ and $L_{j-1}=\{y\}$. By~\eqref{eq:cut} and since $G$ is simple, $(x,y)$ is the only arc that leaves $S_j$. As $x\in S_j$ and $t\notin S_j$, the node $x$ does not reach $t$ without this arc, so $(x,y)$ is not failable. This contradicts~\eqref{eq:cut}.
\end{proof}

Let $j_1>j_2>\dots>j_m$ be those $j\in\{1,\dots,h\}$ with $|L_j|=1$, where $m\ge0$, and let $L_{j_c}=\{y_c\}$. The nodes $y_c$ lie on $P$. We call them \emph{separators}. They divide $V$ into \emph{regions}:
\begin{align*}
V_0&=\{v:d(v)>j_1\},\\
V_c&=\{v:j_{c+1}<d(v)\le j_c\}\quad(1\le c<m),\\
V_m&=\{v:d(v)\le j_m\}\quad(m\ge1),
\end{align*}
and $V_0=V$ if $m=0$. For $c\ge1$ we have $y_c\in V_c$, so at most $V_0$ is empty.

\begin{lemma}\label{lem:enter}
Let $1\le c\le m$.
\begin{enumerate}
\item[(a)] A walk that starts in $V_0\cup\dots\cup V_{c-1}$ and visits $V_c\cup\dots\cup V_m$ enters this set for the first time at $y_c$.
\item[(b)] A simple path from $y_c$ to $t$ does not visit $V_0\cup\dots\cup V_{c-1}$.
\item[(c)] If an arc goes from $V_a$ to $V_{a'}$ with $a<a'$, then $a'=a+1$ and its head is $y_{a+1}$.
\end{enumerate}
\end{lemma}

\begin{proof}
We have $S_{j_c}=V_0\cup\dots\cup V_{c-1}\cup\{y_c\}$. By~\eqref{eq:cut}, every arc that leaves $S_{j_c}$ has tail $y_c$.

(a) Let $z$ be the first node of the walk in $V_c\cup\dots\cup V_m$. If $z\ne y_c$, then $z\notin S_{j_c}$, and the walk reaches $z$ on an arc that leaves $S_{j_c}$ and therefore has tail $y_c$. But $y_c\in V_c$ was then visited before $z$, a contradiction.

(b) If such a path visits $V_0\cup\dots\cup V_{c-1}$, it has to return to $V_c\cup\dots\cup V_m$, which contains $t$. By (a) it then visits $y_c$ a second time.

(c) Apply (a) with $c=a+1$ to the walk consisting of this arc.
\end{proof}

Every $e_j$ has its tail in exactly one region. If the tail of $e_j$ is in $V_c$, let its \emph{index} be $i(e_j)=j-j_{c+1}$ if $c<m$ and $i(e_j)=j$ if $c=m$. Let $g_c$ be the number of arcs $e_j$ with tail in $V_c$. So within $V_c$ the indices are $1,\dots,g_c$, each used once. Let $g=\max_cg_c$.

\subsection{Mixing trees}

\begin{lemma}\label{lem:mix}
For every region $V_c$ let $T^c$ be a spanning in-tree of $G$. Let $M$ contain, for every $c$ and every $v\in V_c\setminus\{t\}$, the arc of $T^c$ with tail $v$. Then $M$ is a spanning in-tree of $G$.
\end{lemma}

\begin{proof}
We have to show that following $M$ from any node leads to $t$. As long as the walk stays in one region $V_c$, it follows the path of $T^c$, which is simple and ends at $t$. So it cannot stay in a region forever without reaching $t$: it reaches $t$ or leaves the region. There are finitely many regions, so the walk can move to a region of smaller index only finitely often in a row. Hence it reaches $t$, or at some time it moves from a region to one of larger index. By Lemma~\ref{lem:enter}(c) it then is at a separator $y_c$.

Suppose the walk is at $y_c$. The path of $T^c$ from $y_c$ to $t$ is simple, so by Lemma~\ref{lem:enter}(b) it does not visit $V_0\cup\dots\cup V_{c-1}$. The walk follows this path until it reaches $t$ or leaves $V_c$. In the second case it enters a region of larger index, and by Lemma~\ref{lem:enter}(c) it does so at $y_{c+1}$. Repeating the argument, the walk goes through $y_c,y_{c+1},\dots$ and reaches $t$ at the latest in $V_m$.
\end{proof}

We now fix the trees of the scheme.
\begin{itemize}
\item $T_0,T_1$ are the two trees of Lemma~\ref{lem:trees} for $G$.
\item For a region $V_c$ and $1\le i\le g_c$, let $e$ be the arc of $P$ with tail in $V_c$ and index $i$. By Lemma~\ref{lem:minus} we can apply Lemma~\ref{lem:trees} to $G-e$. Let $A^{c,i}_0,A^{c,i}_1$ be the resulting trees. They are also spanning in-trees of $G$, and they do not contain $e$.
\item For $1\le i\le g$ and $\beta\in\{0,1\}$, let $M_{i,\beta}$ be the mixture that uses $A^{c,i}_\beta$ in every region $V_c$ with $g_c\ge i$ and $T_0$ in all other regions.
\end{itemize}

For failures in two different regions we use one more family of mixtures. Let $\rho$ be the number of nonempty regions. Put $q(\rho)=0$ if $\rho=1$. For $\rho\ge2$ let $q(\rho)$ be the least integer $q\ge1$ with $\binom{q-1}{\ceil{q/2}}\ge\rho$. This gives
\begin{equation}\label{eq:q}
q(2)=q(3)=4,\qquad q(4)=5,\qquad q(\rho)\le\rho+1\ \text{ for all }\rho\ge4 .
\end{equation}
Indeed, the binomial coefficient is $0,1,1,3,4$ for $q=1,2,3,4,5$. For $\rho\ge4$ and $q=\rho+1$ it is $\binom{\rho}{k}$ with $k=\ceil{(\rho+1)/2}$ and $1\le k\le\rho-1$, hence at least $\rho$.

\begin{lemma}\label{lem:array}
Let $\rho\ge2$ and $q=q(\rho)$. There is a $0/1$ array with $q$ rows and $\rho$ columns such that for any two different columns and any $\beta,\beta'\in\{0,1\}$ some row has $\beta$ in the first and $\beta'$ in the second of these columns.
\end{lemma}

\begin{proof}
This is a known type of binary covering array. Let the first row be $0$ everywhere. Let the columns, restricted to the other $q-1$ rows, be the indicator vectors of $\rho$ different sets of $k=\ceil{q/2}$ rows each. Two different sets of the same size are not contained in each other, which gives the patterns $10$ and $01$. They intersect, since $2k\ge q>q-1$, which gives $11$. The first row gives $00$.
\end{proof}

Let the columns of this array correspond to the nonempty regions. For $1\le k\le q(\rho)$ let $R_k$ be the mixture that uses in each region the tree $T_\beta$, where $\beta$ is the entry of row $k$ in the column of that region. By Lemma~\ref{lem:mix}, all $M_{i,\beta}$ and all $R_k$ are spanning in-trees of $G$.

\subsection{The scheme}

The header values are
\[
\PP,\qquad (i,0),\ (i,1)\ \ (1\le i\le g),\qquad \RR_1,\dots,\RR_{q(\rho)} .
\]
These are $1+2g+q(\rho)$ values. The packet starts with value $\PP$. At a node $v\ne t$, each value proposes one arc:
\begin{itemize}
\item $\PP$ proposes the arc of $P$ with tail $v$ (this value only occurs on $P$);
\item $(i,\beta)$ proposes the arc of $M_{i,\beta}$ with tail $v$;
\item $\RR_k$ proposes the arc of $R_k$ with tail $v$.
\end{itemize}
If the proposed arc has not failed, the packet is sent on it with this value. If it has failed, the value is replaced as follows, and the new value proposes an arc:
\begin{itemize}
\item at a node $v$ with value $\PP$, the new value is $(i,0)$, where $i$ is the index of the arc of $P$ with tail $v$;
\item $(i,0)$ is replaced by $(i,1)$, then $(i,1)$ by $\RR_1$, and $\RR_k$ by $\RR_{k+1}$.
\end{itemize}
In the first case the failed arc is failable if $F$ is valid, by Lemma~\ref{lem:failable}(a), so it is one of the $e_j$ and has an index. If no value is left, the rule is arbitrary; we show that this does not happen for valid $F$. All of this depends only on $v$, the value and $F_v$.

\begin{lemma}\label{lem:correct}
The packet is delivered under every valid $F$.
\end{lemma}

\begin{proof}
The packet uses only arcs of $G-F$, so all nodes that it visits are reachable from $s$ in $G-F$, and Lemma~\ref{lem:failable} applies to them. The values are used in a fixed order and none is used again after it has been replaced. While the value is unchanged, the packet follows $P$ or a spanning in-tree. So it is delivered with this value, or after fewer than $n$ steps it is at a node where the proposed arc has failed.

If the packet meets no failed arc on $P$, it is delivered. Otherwise let $e$ be the first failed arc that it meets, let $x\in V_c$ be its tail and $i$ its index. The value becomes $(i,0)$. We have $g_c\ge i$, so $M_{i,0}$ and $M_{i,1}$ use the trees $A^{c,i}_0$ and $A^{c,i}_1$ in $V_c$, and these do not contain $e$. Since $x\in V_c$, the arcs of $M_{i,0}$ and $M_{i,1}$ with tail $x$ are not $e$. So $e\notin M_{i,0}\cup M_{i,1}$. If $F=\{e\}$, the packet is delivered with value $(i,0)$.

Let $F=\{e,f\}$ with $f\ne e$, and let $z$ be the tail of $f$; $z=x$ is possible. If the packet is not delivered with value $(i,0)$, then $f\in M_{i,0}$ and the packet has reached $z$. So $z$ is reachable from $s$ in $G-F$. By Lemma~\ref{lem:failable}, $e$ and $f$ are failable in $G$, and $f$ is failable in $G-e$.

\emph{Case 1: $z\in V_c$.} This includes $z=x$. Since $f\in M_{i,0}$ and its tail is in $V_c$, we have $f\in A^{c,i}_0$. As $f$ is failable in $G-e$, it does not lie in both $A^{c,i}_0$ and $A^{c,i}_1$, so $f\notin A^{c,i}_1$ and therefore $f\notin M_{i,1}$. Hence $M_{i,1}$ contains no failed arc, and the packet is delivered with value $(i,1)$.

\emph{Case 2: $z\in V_{c'}$ with $c'\ne c$.} Then there are at least two nonempty regions, so $\rho\ge2$. If the packet is not delivered with value $(i,1)$, it gets the value $\RR_1$. Since $e$ is failable in $G$, it lies in at most one of $T_0,T_1$, and the same holds for $f$. Choose $\beta,\beta'$ with $e\notin T_\beta$ and $f\notin T_{\beta'}$. By Lemma~\ref{lem:array} there is a row $k$ with entry $\beta$ in the column of $V_c$ and entry $\beta'$ in the column of $V_{c'}$. The arc of $R_k$ with tail $x$ belongs to $T_\beta$ and is not $e$. The arc of $R_k$ with tail $z$ belongs to $T_{\beta'}$ and is not $f$. So $R_k$ contains no failed arc. The packet is delivered with value $\RR_k$, unless it is delivered with an earlier value.
\end{proof}

In Case 2, the value $(i,1)$ may meet $f$ again, because the index $i$ may have no meaning in $V_{c'}$, or may refer there to another arc of $P$. This is the price for using the same values in all regions.

\subsection{Counting}

\begin{lemma}\label{lem:count}
We have $2g\le n$ if $\rho=1$, $2g\le n-1$ if $\rho=2$, and $2g\le n-3\rho+6$ if $\rho\ge3$.
\end{lemma}

\begin{proof}
Each layer $L_j$ with $1\le j\le h$ that is not $\{y_c\}$ for some $c$ has at least two nodes, and $L_0$ contains $t$. If $L_j$ is a single separator, then $|L_{j-1}|\ge2$ by Lemma~\ref{lem:three}. We bound the sizes of the regions.
\begin{itemize}
\item \emph{$V_c$ with $1\le c<m$.} It consists of the $g_c=j_c-j_{c+1}$ layers $L_{j_c},L_{j_c-1},\dots,L_{j_{c+1}+1}$. The first has one node, the others have at least two. So $|V_c|\ge2g_c-1$. Since $|L_{j_c-1}|\ge2$, we have $j_{c+1}\neq j_c-1$, hence $g_c\ge2$ and $|V_c|\ge3$.
\item \emph{$V_m$ with $m\ge1$.} It consists of $L_{j_m},\dots,L_0$, and $g_m=j_m$. If $g_m=1$, then $|V_m|\ge1+2=3$. If $g_m\ge2$, then $|V_m|\ge1+2(g_m-1)+1=2g_m$. So $|V_m|\ge\max\{3,2g_m\}$.
\item \emph{$V_0$ with $m\ge1$.} It contains the $g_0=h-j_1$ layers $L_h,\dots,L_{j_1+1}$ of at least two nodes each, so $|V_0|\ge2g_0$. If it is not empty, it has at least one node.
\item \emph{$m=0$.} Then $g=g_0=h$ and $n=|V_0|\ge2h+1$.
\end{itemize}

Let $\rho=1$. Either $m=0$ and $n\ge2g+1$, or $m=1$, $V_0=\emptyset$ and $n=|V_1|\ge2g$.

Let $\rho\ge2$. Then $m\ge1$. Let $g=g_c$. Among the other $\rho-1$ nonempty regions, at most one is $V_0$, with at least one node, and each of the others has at least three nodes.
\begin{itemize}
\item If $c=0$, all other regions have at least three nodes, and $n\ge2g+3(\rho-1)$.
\item If $c=m$, then $n\ge2g+3(\rho-2)+1=2g+3\rho-5$.
\item If $1\le c<m$ and $V_0=\emptyset$, then $n\ge(2g-1)+3(\rho-1)=2g+3\rho-4$.
\item If $1\le c<m$ and $V_0\ne\emptyset$, then $V_0,V_c,V_m$ are three nonempty regions, so $\rho\ge3$, and $n\ge(2g-1)+3(\rho-2)+1=2g+3\rho-6$.
\end{itemize}
For $\rho=2$ only the first three items occur, and the smallest of their bounds is $2g+1$. For $\rho\ge3$ the smallest bound is $2g+3\rho-6$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:upper}]
By Lemmas~\ref{lem:reduce} and~\ref{lem:correct}, $1+2g+q(\rho)$ header values suffice. With Lemma~\ref{lem:count} and~\eqref{eq:q} this number is
\begin{itemize}
\item at most $1+n$ for $\rho=1$;
\item at most $1+(n-1)+4=n+4$ for $\rho=2$;
\item at most $1+(n-3)+4=n+2$ for $\rho=3$;
\item at most $1+(n-6)+5=n$ for $\rho=4$;
\item at most $1+(n-3\rho+6)+(\rho+1)=n+8-2\rho\le n-2$ for $\rho\ge5$.
\end{itemize}
So $N(G,s,t)\le n+4$ for every pair $s\ne t$, and $N(n)\le n+4$.
\end{proof}

\section{The bounds in bits}

\begin{proof}[Proof of Corollary~\ref{cor:bits}]
(a) We have $L(n)\ge(n+3)/3$ and $U(n)\le1+4(n-1)/3=(4n-1)/3$. So $U(n)/L(n)\le(4n-1)/(n+3)<4$ and $(n+4)/L(n)\le3(n+4)/(n+3)<4$. If $X\le4Y$, then $\ceil{\log_2X}\le\ceil{2+\log_2Y}=2+\ceil{\log_2Y}$.

(b) Let $L_0=\floor{n/3}\ge3$. Then $L_0\le L(n)\le L_0+2\le2L_0$, so the two sizes in bits differ by at most one. They differ if and only if $L_0\le2^k<L(n)$ for some integer $k$, and then $k\ge2$. The first inequality means $n\le3\cdot2^k+2$. The second means $n+5\ge3(2^k+1)$, that is, $n\ge3\cdot2^k-2$.

(c) If $n\ge18$, then $U(n)\ge1+2\cdot\frac{2(n-1)-2}{3}=\frac{4n-5}3>n+4$. If $n\le13$, then $U(n)\le(4n-1)/3\le n+4$. For $n=14,15,16,17$ the values of $U(n)$ are $17,19,21,21$, and those of $n+4$ are $18,19,20,21$. This proves the first statement.

If $U'(n)=U(n)$, the sizes in bits are equal. Otherwise $U'(n)=n+4$ and $U(n)\le(4n-1)/3<2(n+4)$, so they differ by at most one. They differ if and only if $n+4\le2^k<U(n)$ for some integer $k$, and here $k\ge4$ since $n\ge7$. As $2^k$ is even, $2^k<U(n)$ means $\floor{2(n-1)/3}\ge2^{k-1}$, that is, $n\ge3\cdot2^{k-2}+1$. The condition $3\cdot2^{k-2}+1\le n\le2^k-4$ can hold only if $2^{k-2}\ge5$, that is, $k\ge5$. Conversely, if it holds for some $k\ge5$, then $n+4\le2^k<U(n)$.
\end{proof}

\section{The networks of the lower bound}

\begin{proof}[Proof of Proposition~\ref{prop:exact}]
The proof of Theorem~\ref{thm:lower} shows $N(G_l,s,t)\ge l+2$. We give a scheme with $l+2$ values. The values are the routes
\[
(p,1),\ (q,1),\ (p,l),\ (q,l),\ (p,2),\ \dots,\ (p,l-1)
\]
in this cyclic order. They are different, since $l\ge2$. The packet starts with value $(p,1)$. At $s$ it is sent to $u$ with unchanged value. At any other node $x\neq t$ it follows the route of its value. Suppose that this route leaves $x$ on an arc $y$ that has failed.
\begin{enumerate}
\item[(R1)] If $x\to s$ has not failed, the packet is sent to $s$ with the next value in the cyclic order.
\item[(R2)] If $x\to s$ has failed as well, the packet is sent on the remaining outgoing arc of $x$, if there is one. The new value is $(x',1)$ if $x=u$ and this arc goes to $x'\in\{p,q\}$; it is $(p,1)$ if $x\ne u$ and the head of the arc is some $v_j$; and it is $(p,l)$ if $x\neq u$ and the head is some $b_j$.
\end{enumerate}
For the nodes $q$ and $a_j$ in (R2), and for the nodes after them, this is well defined: from $v_j$ on, the route $(p,1)$ follows the upper chain to $t$, and from $b_j$ on, the route $(p,l)$ follows the lower chain to $t$. So after every step the packet is at a node of the route of its value.

Let $F$ be valid. Then $F$ does not contain $s\to u$, because otherwise $s$ would have no outgoing arc left.

\emph{Case 1: (R2) is never used.} Then the packet tries the routes one after the other, and it is delivered as soon as it tries one that survives. Suppose that none of the $l+2$ listed routes survives. Since $F$ is valid, there is a simple path from $s$ to $t$ in $G_l-F$. It consists of $s\to u$ and a walk from $u$ to $t$ in $H$, that is, one of the $2l$ routes. So some route $(q,j)$ with $2\le j\le l-1$ survives; in particular $l\ge3$. The route $(p,j)$ does not survive, and it differs from $(q,j)$ only in the arcs $u\to p$ and $p\to b_1$. So $F$ contains one of these two arcs. Neither of them lies on $(q,1)$ or $(q,l)$. Since these two routes do not survive and $F$ has at most one more arc, this arc lies on both of them. The only common arc of $(q,1)$ and $(q,l)$ is $u\to q$, since the first continues on the upper and the second on the lower chain. But $u\to q$ lies on the surviving route $(q,j)$, a contradiction.

\emph{Case 2: (R2) is used at a node $x$.} Then $F=\{y,x\to s\}$. Here $x$ is reachable from $s$ in $G_l-F$, so it has an outgoing arc that has not failed. The nodes $v_j$ and $b_j$ have only one outgoing arc besides the one to $s$, so $x$ is none of them. Hence $x\in\{u,p,q\}$ or $x=a_j$ for some $2\le j\le l-1$. These nodes have two outgoing arcs besides the one to $s$, so exactly one remains. Its head is $p$ or $q$ if $x=u$, and $v_1$ or $b_1$ if $x\in\{p,q\}$, and $v_j$ or $b_j$ if $x=a_j$. The packet takes this arc and then follows the route of its new value in $H$. It does not return to $x$, since $H$ has no directed cycle, and both failed arcs have tail $x$. So it is delivered.
\end{proof}

So these networks cannot give a better lower bound for the pair $(s,t)$.

\section{Numerical checks}

The following finite computations agree with the statements above. They are not used in the proofs.
\begin{itemize}
\item For $2\le l\le12$ and zero, one or two added nodes, that is, for $7\le n\le39$, the surviving routes of all $l+2$ failure sets in the proof of Theorem~\ref{thm:lower} were enumerated. They are as stated, they avoid the tails of the failed arcs, and the sets are valid.
\item For $2\le l\le6$, among all valid failure sets of at most two arcs of $G_l$ that satisfy condition (a) of Lemma~\ref{lem:hidden}, the largest family with pairwise disjoint sets of surviving routes has $l+2$ members.
\item For $2\le l\le7$, the scheme of Proposition~\ref{prop:exact} delivers the packet under all valid failure sets of $G_l$.
\item The scheme of Theorem~\ref{thm:upper} was simulated under all valid failure sets on all $384$ directed graphs with the node set $\{0,1,2,3\}$, $s=0$, $t=3$, no arc with tail $t$, and $t$ reachable from $s$. It was also simulated under all valid failure sets on $2100$ random networks with $4$ to $27$ nodes, which together cover one to six nonempty regions. Every packet was delivered, and the number of values was at most $n+4$.
\item Table~\ref{tab:bounds} was computed from the formulas, and parts (a) to (c) of Corollary~\ref{cor:bits} were evaluated for all $n<20000$ in their ranges. For $9\le n\le200$ the lower and the upper bound in bits from Theorems~\ref{thm:lower}, \ref{thm:upper} and~\eqref{eq:known} differ by $1$ or $2$. In the same range, the two bounds of~\cite{src} differ by $3$ for $n=13,14,25,26,49,50,97,98,193,194$ and by $2$ for all other $n$.
\end{itemize}

\section{Limits and open questions}

The exact value of $N(n)$ remains open between $\floor{(n+5)/3}$ and $\min\{n+4,U(n)\}$. For large $n$ these bounds differ by a factor close to $3$. By Proposition~\ref{prop:exact}, a better lower bound needs other networks, or another pair of nodes.

The term $n$ in Theorem~\ref{thm:upper} comes from networks with few regions, in which most layers have exactly two nodes. The scheme spends two values on every arc of $P$ that can fail in such a region. It is open whether fewer values are enough there.

Lemma~\ref{lem:three} uses that there are no parallel arcs. With parallel arcs, two consecutive layers can both consist of a single node, and the counting in Lemma~\ref{lem:count} does not apply. We make no claim for this case.

\section*{Use of AI}

The author chose the problems and is responsible for the content.

\end{document}